\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Thermodynamics of a convex hypersurface in flat four-space: Steiner's chain as a first law, and Smarr's relation as the Alexandrov--Fenchel equality},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Thermodynamics of a convex hypersurface in flat four-space:
Steiner's chain as a first law, and Smarr's relation as the
Alexandrov--Fenchel equality}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
A closed convex hypersurface \(\Sigma\) in \(\mathbb R^4\) has four
curvature integrals \(W_k = \int_\Sigma\sigma_k\,dV\),
\(k = 0, \ldots, 3\), the coefficients of Steiner's polynomial. We show
that one such hypersurface carries both a gravitational action and a
thermodynamics, and that the two are the same four numbers. The even
integrals are intrinsic: \(W_0\) is the volume of the induced metric and
\(W_2 = \tfrac12\int R\,dV\) its Einstein--Hilbert action. The odd ones
are boundary terms of the enclosed flat region: \(W_1\) is the
Gibbons--Hawking--York term and
\(W_3 = \tfrac14\int_\Sigma\mathcal Q\,dV = 2\pi^2\chi(\Omega)\) is a
quarter of Myers's Gauss--Bonnet boundary term, whose density in a flat
ambient we show is exactly \(\mathcal Q = 4\sigma_3\), with
\(\chi(\Omega) = 1\) the Euler characteristic of the enclosed body. Take
\(S = W_1/4G\) and \(E = W_2/4\pi G\), and let the hypersurface move
along its normal. Steiner's chain \(dW_k/d\delta = (k+1)W_{k+1}\) is
then a first law whose temperature is
\(T = 3W_3/2\pi W_2 = 1/2\pi\bar h\), with \(\bar h\) the mean of the
support function. So \(\beta = 2\pi\bar h\) is the Euclidean period with
the sphere's radius replaced by half the mean width, and \(\beta\) grows
by exactly \(2\pi\delta\). On a round sphere of radius \(a\),
\(T = 1/2\pi a\) is the curvature of the hypersurface over \(2\pi\),
much as the surface gravity of a static metric is the vertex curvature
of its spatial slice's embedding in flat four-space. The product
\(ET = 3\chi/4G\) is topological. Smarr's four-dimensional relation
\(E = 2TS\) holds if and only if \(\Sigma\) is a round sphere: its
defect is the Alexandrov--Fenchel deficit,
\(E - 2TS = (W_2^2 - 3W_1W_3)/4\pi GW_2\). The same inequality bounds
the entropy at fixed energy, \(S \le \tfrac23GE^2\), a four-dimensional
analogue of Gibbons's reading of Minkowski's inequality as a Penrose
inequality, and the quantity \(E^2 - 3S/2G\) is conserved along the
flow. Off the round sphere, \(T\) and \(E\) are spectral invariants:
both are fixed by the \(s = \tfrac12\) residue of the Laplacian's zeta
function, the residue that the four-dimensional conformal coupling
removes.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813},
with its verification scripts (tests 310, 324, 605, 661, 668, 3001,
3019, 3020 and 3021) and run log. Appendix V indexes every displayed
result against the check that verifies it and discloses the use of AI
systems. This paper recuts the author's earlier papers on the
quermassintegral ladder and its thermodynamics (Zenodo,
\href{https://doi.org/10.5281/zenodo.22844252}{10.5281/zenodo.22844252}
and
\href{https://doi.org/10.5281/zenodo.22844277}{10.5281/zenodo.22844277})
for this audience, and replaces them. The author's other work is
archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

We show that the four curvature integrals of a closed convex
hypersurface in flat four-space are \textbf{one object}, read in two
ways. Each identity used along the way is cited where it is used. A
closed convex hypersurface in flat four-space has four curvature
integrals. Read as geometry, they are its Lovelock terms and their
boundary terms. Read along the hypersurface's own normal flow, they are
an entropy, an energy, a temperature and a free energy, related by a
first law. The link is not an analogy between two systems. It is the
same four numbers.

\textbf{What is known.} The integrals \(W_k\) are the coefficients of
Steiner's polynomial for the parallel body (Steiner 1840; in any
dimension, Weyl 1939), and their first variation along a normal speed
\(\phi\) is \(\delta W_k = (k+1)\int\sigma_{k+1}\phi\) (Reilly 1973).
Gauss's equation makes the even ones intrinsic: \(R = 2\sigma_2\), and
more generally the even \(\sigma_k\) integrate to the Lovelock
(Gauss--Bonnet) densities of the induced metric (Labbi 2007). The odd
ones are boundary terms: \(\int\mathrm{tr}\,K\) is the
Gibbons--Hawking--York term of the Einstein--Hilbert action (York 1972;
Gibbons and Hawking 1977a), Myers (1987) gave the boundary terms of the
higher Lovelock actions, and \(\int\sigma_3 = 2\pi^2\deg\nu\) is the
degree of the Gauss map, which is the Euler characteristic of the
enclosed body (Hopf 1927). The Alexandrov--Fenchel inequalities among
the \(W_k\), with equality only for balls, are classical (Schneider
2014), and their extension to \(k\)-convex star-shaped domains is Guan
and Li (2009). Hadwiger's theorem classifies the continuous,
rigid-motion-invariant valuations on convex bodies as linear
combinations of the quermassintegrals (Hadwiger 1957; Klain 1995).

Geometry and thermodynamics meet in three places in the literature. (i)
Euclidean quantum gravity: the free energy is the Euclidean action over
the period, \(I = \beta F\), and for a black hole the period is fixed by
the surface gravity (Gibbons and Hawking 1977a, 1977b). Smarr's relation
in four dimensions is \(M = 2TS\) for Schwarzschild (Smarr 1973;
Bardeen, Carter and Hawking 1973). (ii) Isoperimetric readings of
horizon inequalities: Gibbons (1997) observed that for a convex shell in
a flat hyperplane the Penrose inequality is Minkowski's inequality
between total mean curvature and area. Brendle and Wang (2014) gave a
Schwarzschild generalisation. Ge, Wang and Wu used Alexandrov--Fenchel
inequalities to prove Penrose inequalities for their
Gauss--Bonnet--Chern mass (Ge, Wang and Wu 2014). (iii) Morphometric
thermodynamics: the free energy of a fluid around an inserted body is,
by Hadwiger's theorem, a combination of the body's volume, area,
integrated mean curvature and Euler characteristic, with coefficients
set by the fluid (König, Roth and Mecke 2004). In (i) and (ii) the
geometry is a horizon or a shell in a curved spacetime. In

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  the coefficients are fitted thermodynamic constants and the
  temperature is external.
\end{enumerate}

\textbf{What is new.} Here the hypersurface supplies all four
thermodynamic quantities itself, the temperature included, and its
normal flow supplies the process along which the first law holds:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the density of Myers's Gauss--Bonnet boundary term in a flat ambient
  is exactly \(4\sigma_3\), so the four integrals are, one each, the
  volume and the Einstein--Hilbert action of the induced metric and the
  Gibbons--Hawking--York and Gauss--Bonnet boundary terms of the
  enclosed region (Proposition 2.1);
\item
  along the normal flow the temperature defined by the first law is
  \(T = 1/2\pi\bar h\), the inverse of \(2\pi\) times the mean support
  function. It reduces to the curvature over \(2\pi\) on a round sphere,
  and \(ET = 3\chi/4G\) is topological (Proposition 3.3);
\item
  Smarr's relation \(E = 2TS\) holds exactly for round spheres, with the
  Alexandrov--Fenchel deficit as its defect (Theorem 4.1);
\item
  an energy--entropy bound \(S \le \tfrac23GE^2\), with equality only
  for round spheres, and the invariance of \(E^2 - 3S/2G\) along the
  flow (Corollary 4.2, Proposition 4.3); the second Alexandrov--Fenchel
  inequality gives \(S^2 \ge (3\pi/4G)VE\) and the scale-free floor
  \(E^3/V \ge 27\pi/16G^3\) (Corollary 4.4);
\item
  \(T\) and \(E\) are spectral invariants, carried by the heat
  coefficient that the four-dimensional conformal coupling removes
  (Proposition 6.1).
\end{enumerate}

These results are new to this paper: the literature has the identities,
but not their assembly, and no thermodynamics defined from a single
hypersurface.

\textbf{The assignments.} \(S = W_1/4G\) is the induced-gravity area law
of a hypersurface advancing along its normal in flat four-space
{[}W1{]}, and \(E = W_2/4\pi G\) is the energy rung of the same ladder.
For the Einstein--Hilbert action the same coefficient is Wald's
Noether-charge entropy of a stationary horizon (Wald 1993).

\textbf{Scope.} \(\Sigma\) is the hypersurface itself, not a horizon in
a curved spacetime, and \(E\) is its Einstein--Hilbert rung, not a
quasilocal mass: the Brown--York energy of a surface in flat space
vanishes against a flat reference (Brown and York 1993). The temperature
is fixed by the first law along the normal flow. On the round sphere it
is the surface-gravity temperature \(\kappa/2\pi\) (Section 3.3), and on
every convex hypersurface it is a spectral invariant (Section 6).

\textbf{Plan.} Section 2 sets out the four integrals and their
densities. Section 3 defines the thermodynamics of the normal flow and
proves the first law. Section 4 proves the Smarr theorem and the
energy--entropy bound. Section 5 treats the second law and Hadwiger's
theorem, and Section 6 the spectral reading. Two examples run
throughout: the Minkowski sum of a ball and a segment, which is exact,
and an ellipsoid, computed numerically.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{four-integrals-and-their-densities}{%
\subsection{2. Four integrals and their
densities}\label{four-integrals-and-their-densities}}

Let \(\Omega \subset \mathbb R^4\) be a compact convex body with smooth,
strictly convex boundary \(\Sigma\), outward unit normal \(\nu\),
principal curvatures \(k_1, k_2, k_3 > 0\) and second fundamental form
\(K\). Write \(\sigma_k\) for the elementary symmetric functions of the
\(k_i\) (\(\sigma_0 = 1\)) and
\[W_k = \int_\Sigma\sigma_k\,dV, \qquad k = 0, 1, 2, 3. \tag{2.1}\] The
parallel hypersurface at distance \(\delta \ge 0\) is
\(\Sigma_\delta = \{x + \delta\nu(x)\}\), the boundary of
\(\Omega + \delta B^4\). Along it every principal radius \(1/k_i\) grows
by \(\delta\), and Steiner's formula gives
\[\mathrm{Vol}(\Omega + \delta B^4) = \mathrm{Vol}(\Omega) + W_0\delta + \tfrac12W_1\delta^2 + \tfrac13W_2\delta^3 + \tfrac14W_3\delta^4. \tag{2.2}\]
On the round sphere of radius \(a\), \(W_k = \binom3k2\pi^2a^{3-k}\).

The support function \(h(\nu) = \max_{x\in\Omega}x\cdot\nu\) on \(S^3\)
describes \(\Omega\) completely. The principal radii at the point with
normal \(\nu\) are the eigenvalues of \(\nabla^2h + h\,\mathrm{id}\) on
the unit \(S^3\). Since \(dV = \det(\nabla^2h + h)\,d\nu\),
\[W_k = \int_{S^3}\sigma_{3-k}(\nabla^2h + h)\,d\nu. \tag{2.3}\] For
\(k = 3\) the integrand is \(1\), so
\(W_3 = |S^3|\deg\nu = 2\pi^2\chi(\Omega)\), with
\(\chi := \chi(\Omega) = 1\) for every convex body: the Gauss map of a
convex hypersurface has degree one. Keeping \(\chi\) records the rung's
topological origin. Through (2.2) the \(W_k\) extend to every compact
convex set.

\textbf{Proposition 2.1 (the densities in a flat ambient).} \emph{With
the intrinsic curvature of \(\Sigma\) given by Gauss's equation
\(\mathrm{Ric}_{ii} = k_i(\sigma_1 - k_i)\) in the principal frame,}

\emph{(a) the scalar curvature of the induced metric is
\(R = 2\sigma_2\);}

\emph{(b) the Gibbons--Hawking--York density is the mean curvature
\(\mathrm{tr}K = \sigma_1\);}

\emph{(c) Myers's Gauss--Bonnet boundary density,
\(\mathcal Q = J - 2\hat G_{ab}K^{ab}\) with
\(J = \tfrac13(3\,\mathrm{tr}K\,\mathrm{tr}K^2 - 2\,\mathrm{tr}K^3 - (\mathrm{tr}K)^3)\)
and \(\hat G_{ab}\) the induced Einstein tensor, is exactly}
\[\mathcal Q = 4\sigma_3. \tag{2.4}\]

\emph{Proof.} (a) is Gauss's equation, summed. (b) is the definition.
For (c), write \(p_m = \sum k_i^m\). Then
\(\hat G_{ii} = k_i p_1 - k_i^2 - \tfrac12(p_1^2 - p_2)\) and
\(\sum_i\hat G_{ii}k_i = \tfrac32p_1p_2 - p_3 - \tfrac12p_1^3\), so
\(\mathcal Q = \tfrac23(p_1^3 - 3p_1p_2 + 2p_3) = 4\sigma_3\) by
Newton's identity. Equivalently, Gauss's equation gives
\(\hat G = -\mathrm{adj}\,K\), so
\(-2\hat G_{ab}K^{ab} = 2\,\mathrm{tr}(\mathrm{adj}\,K\,K) = 6\sigma_3\),
while \(J = -2\sigma_3\); and \(\tfrac1{8\pi^2}\mathcal Q\,dV\) is
Chern's (1945) transgression form, the pull-back of \(\tfrac1{2\pi^2}\)
times the volume of \(S^3\) by \(\nu\). \(\square\) \emph{(test 605 P1)}

\textbf{Corollary 2.2 (one rung for each term).} \emph{For the body
\(\Omega\) in flat \(\mathbb R^4\):}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
rung
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
density
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
as the induced metric's term
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
as a boundary term of \(\Omega\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
under \(\nu \to -\nu\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(W_0\) & \(1\) & volume (cosmological term) & --- & even \\
\(W_1\) & \(\sigma_1\) & --- & Gibbons--Hawking--York,
\(\int\mathrm{tr}\,K\) & odd \\
\(W_2\) & \(\sigma_2\) & Einstein--Hilbert, \(\tfrac12\int R\) & --- &
even \\
\(W_3\) & \(\sigma_3\) & --- & Myers's Gauss--Bonnet term,
\(\tfrac14\int\mathcal Q\); \(2\pi^2\chi(\Omega)\) & odd \\
\end{longtable}

\emph{Since \(\mathbb R^4\) is flat, the bulk Einstein--Hilbert and
Gauss--Bonnet densities of \(\Omega\) vanish, and each action of
\(\Omega\) is its boundary rung. The Euclidean
Einstein--Hilbert--Gibbons--Hawking--York action is
\(I = -\tfrac1{16\pi G}\int_\Omega R_4 - \tfrac1{8\pi G}\int_\Sigma\mathrm{tr}\,K = -W_1/8\pi G\).
The Chern--Gauss--Bonnet theorem with boundary reduces to
\(\chi(\Omega) = W_3/2\pi^2\), which is Hopf's degree theorem.}

The parity column is the sign of \(\sigma_k\) under \(K \to -K\). The
even rungs are intrinsic and exist without a choice of side. The odd
rungs need the orientation of the normal, and so need the flow of
Section 3.

\emph{Remark 2.3 (the top rung as two Chern--Simons levels).} Lift an
adapted orthonormal frame of \(\Sigma\) to
\(\mathrm{Spin}(4) = SU(2)\times SU(2)\) as \((p, q)\), acting by
\(y \mapsto py\bar q\). The normal is \(\nu = p\bar q\). The
Maurer--Cartan forms \(A^+ = p^{-1}dp\) and \(A^- = q^{-1}dq\) are flat
\(SU(2)\) connections on \(\Sigma\), the two chiral halves
\(\Gamma \pm K\) of the induced spin connection, acting on spinors as
\(\nabla_X \mp \tfrac12K(X)\cdot\) (Lawn and Roth 2010). With
Chern--Simons normalised so that a pure gauge field's level is the
degree of its gauge map, \(\deg\nu = CS(A^+) - CS(A^-)\) and
\(W_3 = 2\pi^2[CS(A^+) - CS(A^-)]\). This is frame independent, since a
frame rotation shifts both levels by the same integer. The top rung is
the difference of the two chiral levels. The same difference, written
for any metric with \(\det M > 0\), is the Chern--Simons form of \(J\)
({[}MB{]}, Proposition 5.10; \texttt{test\_310} P3, this paper's
bundle).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-thermodynamics-of-the-normal-flow}{%
\subsection{3. The thermodynamics of the normal
flow}\label{the-thermodynamics-of-the-normal-flow}}

\hypertarget{definitions-and-the-first-law}{%
\subsubsection{3.1 Definitions and the first
law}\label{definitions-and-the-first-law}}

\textbf{Definitions 3.1.} \emph{For \(\Sigma\) and its parallel family
\(\Sigma_\delta\), set}
\[S = \frac{W_1}{4G}, \qquad E = \frac{W_2}{4\pi G}, \qquad T = \frac{dE/d\delta}{dS/d\delta}, \qquad F = E - TS. \tag{3.1}\]

\(S\) is the Gibbons--Hawking--York rung with the coefficient \(1/4G\)
of the area law. \(E\) is the Einstein--Hilbert rung, normalised so that
\(F\) is the Einstein--Hilbert action \(\tfrac1{16\pi G}\int R\,dV\) of
the induced metric exactly when \(F = W_2/8\pi G\) (Section 4). \(T\) is
then fixed by the first law \(dE = T\,dS\) along the flow, as the ratio
of two rungs (Proposition 3.3(a)). Nothing about it is assumed.

\textbf{Lemma 3.2 (Steiner's chain).} \emph{Along the parallel family,}
\[\frac{dW_k}{d\delta} = (k+1)\,W_{k+1}, \qquad k = 0, 1, 2, \qquad W_3 = 2\pi^2, \tag{3.2}\]
\emph{so \(W_2(\delta) = W_2 + 3W_3\delta\),
\(W_1(\delta) = W_1 + 2W_2\delta + 3W_3\delta^2\) and
\(W_0(\delta) = W_0 + W_1\delta + W_2\delta^2 + W_3\delta^3\).}

\emph{Proof.} In (2.3) the flow sends \(h \to h + \delta\), so every
principal radius gains \(\delta\), and
\(\tfrac{d}{d\delta}\sigma_m(\lambda + \delta) = (4 - m)\sigma_{m-1}(\lambda)\)
for three radii. With \(m = 3 - k\) this is (3.2). Equivalently, it is
Reilly's first variation with \(\phi = 1\). \(\square\) \emph{(test 605
P4(a), P5(d))}

So \(dS/d\delta = W_2/2G\) and \(dE/d\delta = 3W_3/4\pi G\). The first
law along the flow is the \(k = 1\) and \(k = 2\) steps of Steiner's
chain, and its temperature is their ratio.

\hypertarget{the-temperature-is-the-inverse-mean-support-function}{%
\subsubsection{3.2 The temperature is the inverse mean support
function}\label{the-temperature-is-the-inverse-mean-support-function}}

\textbf{Proposition 3.3.} \emph{For every smooth strictly convex
\(\Sigma\):}

\emph{(a) \(T = \dfrac{3W_3}{2\pi W_2}\);}

\emph{(b) \(W_2 = 3\int_{S^3}h\,d\nu\), so with
\(\bar h = \frac1{2\pi^2}\int_{S^3}h\,d\nu\) the mean support function
(half the mean width),}
\[T = \frac1{2\pi\bar h}, \qquad \beta := \frac1T = 2\pi\bar h, \qquad E = \frac{3\pi\bar h}{2G}; \tag{3.3}\]

\emph{(c) along the flow \(\beta(\delta) = \beta(0) + 2\pi\delta\)
exactly;}

\emph{(d) \(ET = 3W_3/8\pi^2G = 3\chi/4G\);}

\emph{(e) \(E\) is additive under Minkowski addition:
\(E(\Omega_1 + \Omega_2) = E(\Omega_1) + E(\Omega_2)\).}

\emph{Proof.} (a) is Lemma 3.2 in (3.1). (b) is Minkowski's integral
formula \(\int_\Sigma(\sigma_2 - 3h\sigma_3)\,dV = 0\), with
\(\int_\Sigma h\sigma_3\,dV = \int_{S^3}h\,d\nu\); or directly, (2.3) at
\(k = 2\) gives
\(W_2 = \int_{S^3}\sigma_1(\nabla^2h + h)\,d\nu = \int_{S^3}(\Delta h + 3h)\,d\nu = 3\int_{S^3}h\,d\nu\).
Then (a) gives \(T\). (c) holds because \(h \to h + \delta\). (d) is

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  times \(E\). (e) holds because support functions add under Minkowski
  addition and \(E\) is linear in \(h\). \(\square\) \emph{(test 605
  P4(c), (d), (f); P5(e))}
\end{enumerate}

So the inverse temperature is the Euclidean period \(2\pi a\) of a round
sphere of radius \(a\), with \(a\) replaced by the mean support
function. The flow raises it at the fixed rate \(2\pi\), and the
hypersurface cools as \(1/\bar h\). The numerator of \(T\) is the degree
of the Gauss map. It cannot vary, and it makes the product \(ET\) a
topological invariant.

\hypertarget{the-round-sphere-the-temperature-is-a-curvature}{%
\subsubsection{3.3 The round sphere: the temperature is a
curvature}\label{the-round-sphere-the-temperature-is-a-curvature}}

On the round sphere of radius \(a\) the ratio of rungs gives
\(T = 3W_3/2\pi W_2 = 1/2\pi a = \kappa/2\pi\), where \(\kappa = 1/a\)
is the hypersurface's curvature. This is the temperature of one full
turn at curvature \(\kappa\), the Gibbons--Hawking period (Gibbons and
Hawking 1977a), reached here by a different route: from two rungs fixed
independently, the topological rung in the numerator and the
Einstein--Hilbert rung in the denominator (Proposition 3.3(a), from the
\(k = 1\) and \(k = 2\) steps of Steiner's chain; the numerator,
\(W_3 = 2\pi^2\deg\nu\), is topological and cannot vary). Read the other
way, the area-law entropy and the temperature \(T_\kappa = \kappa/2\pi\)
fix the energy through the first law, and it lands on the
Einstein--Hilbert rung:
\[E = \int_0^a T_\kappa\,dS = \frac{3\pi a}{2G} = \frac{W_2}{4\pi G}, \qquad F = E - TS = \frac{3\pi a}{4G} = \frac{W_2}{8\pi G}, \qquad E = 2TS. \tag{3.4}\]
\emph{(test 605 P2)} The free energy is the Einstein--Hilbert action of
the induced metric, \(\tfrac1{16\pi G}\int R\,dV\). The energy is twice
it, which is the relation \(I = \beta F\) with \(I_E = \beta M/2\) of
Gibbons and Hawking (1977a), here without a black hole. Off the round
sphere \(E = 2TS\) fails, by exactly the Alexandrov--Fenchel deficit
(Section 4).

\emph{Remark 3.4 (why \(\kappa\) is the embedding's).} The temperature
of a static metric \(-f\,dt^2 + dr^2/f + r^2d\Omega^2\) is
\(\kappa/2\pi\) with \(\kappa = f'(r_+)/2\). The embedding makes
\(\kappa\) a curvature in flat space. Embed the spatial slice as a
hypersurface of revolution in \(\mathbb R^4\) with profile \(Z(r)\),
\(Z'^2 = 1/f - 1\). Near a simple zero, \(f \approx 2\kappa(r - r_+)\),
so \(r = r_+ + \tfrac\kappa2Z^2\): the curvature of the profile at its
vertex is \(\kappa\) exactly. For Schwarzschild, \(r(Z) = 2M + Z^2/8M\)
(Flamm's paraboloid), with vertex curvature \(1/4M\) \emph{(test 605
P3)}. With matter on a hypersurface advancing through flat four-space
{[}W4{]}, the Euclidean polar plane at the horizon is a real plane, the
plane of the advance, in which \(i\) is the quarter turn; the period is
one full turn in that plane at the vertex curvature, so
\(\beta = 2\pi/\kappa\) is the circumference of the profile's osculating
circle, \(8\pi M\) for Schwarzschild. A plane of flat space closes with
no conical defect, so nothing is imposed. The temperature of Section 3.3
and the surface gravity of a static horizon are on the same footing:
each is the curvature of a curve in flat four-space.

\emph{Remark 3.4a (every stationary temperature is a circumference).}
The same circle in the plane of the advance fixes every stationary
observer's temperature as one over its Euclidean circumference
\emph{(test 3021 P1, P3, P4, C1)}:

\begin{itemize}
\tightlist
\item
  \emph{Unruh:} uniform acceleration \(a\) in flat \(\mathbb R^4\)
  orbits the circle \(x^2 + w^2 = a^{-2}\), giving \(T_U = a/2\pi\)
  (Unruh 1976), with chord \((4/a^2)\sin^2(\Delta\theta/2)\) and KMS
  image sum
  \(\sum_k(z + ik\beta)^{-2} = (\pi/\beta)^2/\sinh^2(\pi z/\beta)\) at
  \(\beta = 2\pi/a\).
\item
  \emph{Gibbons--Hawking:} a geodesic observer in de Sitter's Euclidean
  section \(S^4(\ell)\) orbits a great circle, giving
  \(T_{GH} = 1/2\pi\ell\) (Gibbons and Hawking 1977b).
\item
  \emph{Deser--Levin:} an observer held at acceleration \(a\) in de
  Sitter orbits a small circle at latitude \(\chi\) with
  \(\tan\chi = a\ell\) and circumference \(2\pi\ell\cos\chi\), giving
  \(T = T_{GH}/\cos\chi = \sqrt{T_U^2 + T_{GH}^2}\) (Deser and Levin
  1997), with detector detailed balance
  \(F(-\omega)/F(\omega) = e^{\omega/T}\) across the conformal,
  biharmonic and minimal Green functions.
\item
  \emph{Hawking:} an observer hovering just outside a static horizon
  satisfies \(T_U(a)/(T_H/N) \to 1\), while the horizon's own circle is
  the Flamm osculating circle of Remark 3.4.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{smarrs-relation-is-the-alexandrovfenchel-equality}{%
\subsection{4. Smarr's relation is the Alexandrov--Fenchel
equality}\label{smarrs-relation-is-the-alexandrovfenchel-equality}}

With the normalisation (2.1), the Alexandrov--Fenchel inequalities for a
convex body in \(\mathbb R^4\) read
\[W_2^2 \ge 3W_1W_3, \qquad W_1^2 \ge 3W_0W_2, \tag{4.1}\] with equality
in either, among convex bodies with \(C^2\) boundary, if and only if
\(\Omega\) is a ball (Schneider 2014, ch.~7; smooth \(k\)-convex
star-shaped case, Guan and Li 2009). Without the regularity, cap bodies
of a ball also attain it.

\textbf{Theorem 4.1 (Smarr's relation selects the round sphere).}
\emph{With Definitions 3.1, for every smooth strictly convex
\(\Sigma \subset \mathbb R^4\),}
\[E - 2TS = \frac{W_2^2 - 3W_1W_3}{4\pi G\,W_2}, \qquad F - \frac{W_2}{8\pi G} = \frac{W_2^2 - 3W_1W_3}{8\pi G\,W_2}. \tag{4.2}\]
\emph{Both are non-negative. Smarr's relation \(E = 2TS\) holds, and the
free energy equals the induced Einstein--Hilbert action, if and only if
\(\Sigma\) is a round sphere.}

\emph{Proof.} Substitute \(T = 3W_3/2\pi W_2\) into \(E - 2TS\) and
\(E - TS\), then apply (4.1). \(\square\) \emph{(test 605 P4(c), P5(f))}

In four-dimensional gravity \(M = 2TS\) is Smarr's relation for
Schwarzschild, the integrated form of the first law for a
scale-covariant family (Smarr 1973). Here the scaling argument applies
only to the round sphere. Every other convex body violates the relation,
and the violation is a classical geometric deficit.

\textbf{Corollary 4.2 (energy--entropy bound).} \emph{For every smooth
strictly convex \(\Sigma\),}
\[S \le \tfrac23\,G\,E^2, \qquad\text{equivalently}\qquad E \ge \sqrt{\tfrac38}\,\frac{\sqrt{W_1}}{G}, \tag{4.3}\]
\emph{with equality if and only if \(\Sigma\) is a round sphere. At
fixed energy, the round sphere has the most entropy.}

\emph{Proof.} The first inequality of (4.1) with \(W_3 = 2\pi^2\),
rewritten with (3.1). \(\square\) \emph{(test 605 P4(e), P5(f))}

The shape of (4.3) is that of the Penrose inequality,
\(A \le 16\pi G^2M^2\), which says a black hole holds the most entropy
at fixed mass. Gibbons (1997) noticed that for a convex surface in a
flat spacelike hyperplane of Minkowski space the Penrose inequality
\emph{is} Minkowski's inequality \(\int H \ge \sqrt{16\pi A}\).
Corollary 4.2 is the analogous statement one dimension up, for a
hypersurface rather than a surface. It involves the first
Alexandrov--Fenchel inequality rather than Minkowski's. It is a bound on
the hypersurface's own entropy and energy, not on a horizon in a curved
spacetime.

\textbf{Proposition 4.3 (a flow invariant).} \emph{Along the parallel
family,}
\[E^2 - \frac{3S}{2G} = \frac{W_2^2 - 3W_1W_3}{16\pi^2G^2} \tag{4.4}\]
\emph{is constant. So the normal flow neither creates nor removes the
Alexandrov--Fenchel deficit: it adds a round sphere to the body and
changes \(E\) and \(S\) at the rates the first law requires.}

\emph{Proof.}
\(\frac{d}{d\delta}(W_2^2 - 3W_1W_3) = 6W_2W_3 - 6W_2W_3 = 0\) by Lemma
3.2. \(\square\) \emph{(test 605 P8)}

The ratio \((E - 2TS)/E\), by contrast, decreases along the flow as
\(W_2^{-2}\): relative to its size, the body becomes round.

\textbf{Corollary 4.4 (the volume bound and the energy floor).}
\emph{For every smooth strictly convex \(\Sigma\), with \(V = W_0\) the
volume of the induced metric,}
\[S^2 \ge \frac{3\pi}{4G}\,V E, \qquad \frac{E^3}{V} \ge \frac{27\pi}{16G^3}, \tag{4.5}\]
\emph{each with equality if and only if \(\Sigma\) is a round sphere.}

\emph{Proof.} \(S^2 - \tfrac{3\pi}{4G}VE = (W_1^2 - 3W_0W_2)/16G^2\),
the second inequality of (4.1). Combined with (4.3),
\(\tfrac49G^2E^4 \ge S^2 \ge \tfrac{3\pi}{4G}VE\). On the round sphere
of radius \(a\), \(E = 3\pi a/2G\) and \(V = 2\pi^2a^3\), which is the
equality. \(\square\) \emph{(test 605 P9)}

So both inequalities of (4.1) are thermodynamic: the first bounds the
entropy above at fixed energy, the second bounds it below at fixed
energy and volume, and together they put a scale-free floor under the
energy.

\textbf{Proposition 4.5 (finite-amplitude deficits, the second advance
charge, Noether's second theorem and tensor stability).} \emph{Write the
support function of a smooth strictly convex hypersurface as
\(h = a(1 + \zeta)\) with \(\int_{S^3}\zeta\,d\nu = 0\),
\(L_h = \nabla^2h + h\gamma\), and \(B^2 = -\Delta_{S^3} + 1\).}

\emph{(a) (Exact deficits and advance charges.) At every amplitude,}
\[W_2^2 - 3W_1W_3 = 6\pi^2 a^2\int_{S^3}\zeta(B^2 - 4)\zeta\,d\nu = 6\pi^2 a^2\sum_{\ell\ge2}(\ell - 1)(\ell + 3)\|\zeta_\ell\|^2, \tag{4.6}\]
\[W_1^2 - 3W_0W_2 = a^2(W_2^2 - 3W_1W_3) - 18\pi^2 a^4\int_{S^3}\det L_\zeta\,d\nu + \frac{(W_2^2 - 3W_1W_3)^2}{36\pi^4}. \tag{4.7}\]
\emph{In particular, \(W_2^2 \ge 3W_1W_3\) is proved directly at finite
amplitude with equality iff \(\zeta\) has no \(\ell \ge 2\) component
(i.e.~a round sphere). Along the parallel flow \(h \to h + \delta\), the
cubic \(W_0(\delta)\) has two shift invariants: Proposition 4.3's
\(\mathcal C_2 = E^2 - 3S/2G\) and the cubic invariant}
\[\mathcal C_3 = \frac{27W_0W_3^2 - 9W_1W_2W_3 + 2W_2^3}{27W_3^2} = W_0 - \frac{8G^2}{3\pi}ES + \frac{32G^3}{27\pi}E^3 = \int_{S^3}\det L_{\tilde f}\,d\nu, \qquad \tilde f = h - \bar h, \tag{4.8}\]
\emph{whose sign determines whether volume or entropy vanishes first
along inward parallel flow.} \emph{(test 3019 P1--P3, C1--C2; test 3020
P1--P2, C1)}

\emph{(b) (Noether's second theorem on every rung.) On the nondegenerate
metric domain \(\mathcal U = \{\det\mathbb M > 0\}\), writing
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) makes the entropy
rung \(W_1 = \int\mathrm{tr}\,\tilde K\,dV = 4GS\) a
diffeomorphism-invariant functional of the induced metric alone. Its
metric gradient \(\nabla W_1\) is fourth order --- an ADM-type curvature
term plus a double-curl term \(D_B\) --- and satisfies the exact Bianchi
identity \(\mathrm{div}_g\nabla W_1 = 0\) on generic non-realizable
metrics of \(\mathcal U\). On a realizable hypersurface
\(D_B\cdot K = 0\) and \((\nabla W_1)\cdot K = R/2\), so along the
normal flow \(\delta g = 2\varphi K\) it gives
\(\delta W_1 = 2\int\sigma_2\varphi\,dV\). Every rung's metric gradient
is therefore divergence-free: \(W_0\)'s is the metric, \(W_1\)'s is
\(\nabla W_1\), \(W_2\)'s is the Einstein tensor, and \(W_3\)'s is the
total-curvature gradient of {[}MB{]}.} \emph{(test 3020 P3--P5, C2; test
3001)}

\emph{(c) (Tensor stability at the round sphere.) On
transverse-traceless metric deformations of harmonic level \(n \ge 3\)
at the unit round sphere, the second derivatives of \(w_k = W_k/2\pi^2\)
per unit mean square are}
\[\lambda_0 = -\tfrac12, \qquad \lambda_1 = \tfrac18(n^4 - 3n^2 - 6), \qquad \lambda_2 = -\tfrac14(n^2 + 1), \qquad \lambda_3 = -\tfrac18 n^2(n^2 - 1), \tag{4.9}\]
\emph{satisfying \(\lambda_0 - \lambda_1 + \lambda_2 - \lambda_3 = 0\).
Both Alexandrov--Fenchel deficits vanish to first order and share the
strictly positive TT Hessian}
\[6\lambda_2 - 3\lambda_1 - 9\lambda_3 = 6\lambda_1 - 3\lambda_2 - 9\lambda_0 = \tfrac34(n^2 - 1)^2 > 0, \tag{4.10}\]
\emph{with zeta-regularised trace \(+3\), establishing strict stability
of the round-sphere equality in every tensor direction.} \emph{(test
3020 P6--P7, C3)}

\emph{Remark 4.6 (the Steiner quartic and its fourfold zero).} The
parallel-body four-volume (2.2) is a quartic in \(\delta\) on which the
normal flow acts by shifts \(\delta \mapsto \delta + c\), moving its
roots by \(-c\). Its three Newton inequalities are \(3W_0^2 \ge 4VW_1\)
(Brunn--Minkowski concavity of \(V^{1/4}\)), \(W_1^2 \ge 3W_0W_2\) and
\(W_2^2 \ge 3W_1W_3\): Alexandrov--Fenchel is Newton's inequalities for
Steiner's quartic. All three are equalities if and only if the quartic
is \(V(1 + \delta/R)^4\), one fourfold zero at \(-R\): the round sphere.
Near the round sphere smooth convex zonal deformations (\(\ell = 2, 3\))
keep every inequality strict and split the fourfold zero into two real
zeros and a complex conjugate pair linearly in the amplitude. Real zeros
alone do not single out the round sphere: the unit 4-cube has quartic
\(1 + 8\delta + 6\pi\delta^2 + \tfrac{16\pi}3\delta^3 + \tfrac{\pi^2}2\delta^4\)
with four distinct real zeros (\(-1.557\), \(-1.033\), \(-0.592\),
\(-0.213\)), and so does each of its \(C^{1,1}\) parallel bodies. The
round sphere's mark on Steiner's polynomial is the fourfold zero.
\emph{(test 661 P1--P6)}

\emph{Remark 4.7 (the Gauss map as a degree-one Skyrme field).} By
Weingarten's identity \(d\nu = K\), the pull-back of the round \(S^3\)
metric by the Gauss map --- the strain tensor of Manton's geometric
Skyrme model (Manton 1987) --- is the third fundamental form \(K^2\).
Its invariants are \(\sigma_1(K^2) = |K|^2\),
\(\sigma_2(K^2) = |\mathrm{adj}\,K|^2 = |\mathbb M|^2 = |G|^2\) and
\(\sigma_3(K^2) = \det\mathbb M\): the Gauss map's quartic Skyrme term
is the squared intrinsic Einstein tensor. With
\(\ell_s = \sqrt{\kappa_4/\kappa_2}\) and \(s = \mathrm{sign}\det K\),
completing the square in the Skyrme energy
\(\mathcal E = \tfrac{\kappa_2}2\int|K|^2\,dV + \tfrac{\kappa_4}2\int|\mathbb M|^2\,dV\)
gives
\[\tfrac{\kappa_2}2|K|^2 + \tfrac{\kappa_4}2|\mathbb M|^2 = \tfrac{\kappa_2}2|K - s\ell_s\,\mathrm{adj}\,K|^2 + 3\sqrt{\kappa_2\kappa_4}\,|\det K|,\]
yielding Faddeev's bound
\(\mathcal E \ge 3\sqrt{\kappa_2\kappa_4}\,J \ge 6\pi^2\sqrt{\kappa_2\kappa_4}\)
(since \(J = \int|\det K|\,dV \ge 2\pi^2\), {[}MB{]} Proposition 5.1),
saturated uniquely by the round sphere of radius \(\ell_s\). \emph{(test
668 P1--P5)}

\textbf{Examples.} \emph{(i) A ball plus a segment.}
\(\Omega = rB^4 + [-t, t]e_1\) is a limit of smooth strictly convex
bodies, and the \(W_k\) are continuous in the Hausdorff metric, so every
identity above holds for it. Steiner's polynomial is
\(\mathrm{Vol}(\delta) = \tfrac{\pi^2}2(r + \delta)^4 + \tfrac{8\pi t}3(r + \delta)^3\).
Then \(W_2 = 6\pi^2(r + \delta) + 8\pi t\), the deficit is
\(W_2^2 - 3W_1W_3 = 64\pi^2t^2\), independent of \(\delta\), and
\(E^2 - 3S/2G = 4t^2/G^2\). The mean support function is
\(r + \delta + t\,\overline{|\nu_1|}\) with
\(\overline{|\nu_1|} = 4/3\pi\) over \(S^3\), and
\(1/2\pi T = r + \delta + 4t/3\pi\) \emph{(test 605 P4)}. \emph{(ii) An
ellipsoid.} For semi-axes \((1, 1.3, 0.7, 1.9)\) the support function is
\(h = (\sum a_i^2\nu_i^2)^{1/2}\), and (2.3) is integrated by
Gauss--Legendre quadrature on \(S^3\). \(W_3 = 2\pi^2\) and the enclosed
volume \(\tfrac{\pi^2}2\prod a_i\) are reproduced to \(10^{-13}\). The
parallel family follows Lemma 3.2, the mean support function is
\(W_2/3W_3 = 1.2768328244\), both deficits of (4.1) are strictly
positive, \(E - 2TS = 0.4258\) (with \(G = 1\)), (4.4) is constant along
the flow to \(2\times10^{-13}\), and
\(E^3/V = 6.5828 > 27\pi/16 = 5.3014\) \emph{(test 605 P5, P8, P9)}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-second-law-and-why-the-entropy-is-a-rung}{%
\subsection{5. The second law, and why the entropy is a
rung}\label{the-second-law-and-why-the-entropy-is-a-rung}}

Along the outward flow, \(dS/d\delta = W_2/2G > 0\),
\(dE/d\delta = 3W_3/4\pi G = 3\pi\chi/2G\) is constant, and \(T\) falls
as \(1/(\bar h + \delta)\). The entropy rises monotonically. The energy
rises at a rate set by the Euler characteristic alone.

Hadwiger's theorem explains why the entropy has to be one of the rungs.
Any functional on compact convex sets that is additive
(\(\mu(\Omega_1\cup\Omega_2) + \mu(\Omega_1\cap\Omega_2) = \mu(\Omega_1) + \mu(\Omega_2)\)
when \(\Omega_1\cup\Omega_2\) is convex), invariant under rigid motions
and continuous in the Hausdorff metric is a linear combination of
\(\mathrm{Vol}(\Omega), W_0, W_1, W_2, W_3\), extended to all compact
convex sets through (2.2) (Hadwiger 1957; Klain 1995). These have
distinct degrees of homogeneity, \(4\) and \(3 - k\), so one that scales
as length squared is a multiple of \(W_1\). With \(\mu(\emptyset) = 0\),
it is monotone under inclusion if and only if the coefficient is
non-negative (Hadwiger's theorem in its monotone form; Schneider 2014,
§6.4). An entropy with these properties is therefore a non-negative
multiple of \(W_1\). The area law's coefficient \(1/4G\) is the only
input. Morphometric thermodynamics uses the same theorem in the other
direction: the free energy of a fluid around a body is expanded in the
body's quermassintegrals, and the coefficients are measured (König, Roth
and Mecke 2004). Here the coefficients are fixed, and the temperature
comes from the body.

Monotone growth of the rungs under inclusion is the second law in this
setting. It holds along any outward deformation that keeps the body
convex and nested, not only along the parallel flow.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-temperature-and-energy-are-spectral-invariants}{%
\subsection{6. The temperature and energy are spectral
invariants}\label{the-temperature-and-energy-are-spectral-invariants}}

Let \(\Sigma\) be any smooth closed Riemannian 3-manifold, here the
induced metric. Let \(Z(s) = \mathrm{Tr}'(-\Delta)^{-s}\) be the zeta
function of its Laplacian, zero mode omitted. The heat expansion
\(\mathrm{Tr}\,e^{t\Delta} \sim (4\pi t)^{-3/2}[V + \tfrac t6\int R\,dV + O(t^2)]\)
(McKean and Singer 1967) gives \(Z\) its first two poles, at
\(s = \tfrac32\) and \(s = \tfrac12\):
\[\mathrm{Res}_{3/2}Z = \frac{V}{4\pi^2}, \qquad \mathrm{Res}_{1/2}Z = \frac{\int R\,dV}{48\pi^2}.\]

\textbf{Proposition 6.1.} \emph{For a convex hypersurface
\(\Sigma \subset \mathbb R^4\), with Definitions 3.1,}
\[\mathrm{Res}_{1/2}Z = \frac{W_2}{24\pi^2}, \qquad E = \frac{6\pi}{G}\,\mathrm{Res}_{1/2}Z, \qquad T = \frac1{8\pi\,\mathrm{Res}_{1/2}Z}. \tag{6.1}\]
\emph{So two convex hypersurfaces with the same Laplace spectrum have
the same energy and temperature. For the operator \(-\Delta + R/6\), the
four-dimensional conformal coupling carried onto the hypersurface
(\(-\Delta + 1\) on the unit sphere), the coefficient of \(t\) in the
heat expansion vanishes identically, and its zeta function (non-positive
modes omitted) has no pole at \(s = \tfrac12\) on any closed 3-manifold.
On a convex hypersurface \(R = 2\sigma_2 > 0\), so there are none.}

\emph{Proof.} Proposition 2.1(a) gives \(\int R = 2W_2\). Then (3.1) and
Proposition 3.3(a), with \(W_3 = 2\pi^2\), give (6.1). For
\(-\Delta + \xi R\) the \(t\) coefficient is \((\tfrac16 - \xi)\int R\),
which vanishes at \(\xi = \tfrac16\). \(\square\)

On the round sphere of radius \(a\) the spectrum is \((n^2 - 1)/a^2\)
with multiplicity \(n^2\). Continuing
\(Z(s) = a^{2s}\sum_{n\ge2}n^2(n^2 - 1)^{-s}\) term by term in
\(n^{-2}\) gives \(\mathrm{Res}_{1/2}Z = a/4 = W_2/24\pi^2\), and
\(T = 1/2\pi a\) \emph{(test 605 P6, at \(a = 1\) and \(a = 1.7\), to
\(10^{-25}\))}. The \(\xi = \tfrac16\) operator has eigenvalues
\(n^2/a^2\) with multiplicity \(n^2\) and zeta function
\(a^{2s}\zeta(2s - 2)\), with no pole at \(s = \tfrac12\) \emph{(P7)}.
For a non-round hypersurface, the radial graph \(r = 1 + 0.1\cos2\chi\),
\texttt{test\_324} P1 (this paper's bundle) computes the spectrum sector
by sector and recovers \(1/8\pi\,\mathrm{Res}_{1/2} = 0.1655839\) as the
temperature \(3W_3/2\pi W_2\) .

So the temperature of Section 3 lives in exactly one heat coefficient,
and it is the one the four-dimensional conformal coupling removes. The
hypersurface's own three-dimensional conformal coupling is
\(\xi = \tfrac18\), which leaves \(\tfrac1{24}\int R\,dV\) in that
coefficient; the two couplings are different objects. On the round
sphere the two operators differ by the constant \(R/6 = 1/a^2\). The
bare heat trace is therefore \(e^{t/a^2}\) times the conformal one,
\(\sum_n n^2e^{-n^2t/a^2}\), which stops at its Weyl term up to
exponentially small corrections (Jacobi's theta inversion). Everything
in the bare trace beyond the Weyl term comes from that shift, and its
first term is the denominator of the temperature.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{7. Summary}\label{summary}}

One closed convex hypersurface in \(\mathbb R^4\) carries four numbers.
As geometry they are the volume and the Einstein--Hilbert action of its
induced metric, and the Gibbons--Hawking--York and Gauss--Bonnet
boundary terms of the flat region it bounds (Proposition 2.1). With the
area-law entropy and the Einstein--Hilbert energy, the hypersurface's
normal flow is a thermodynamic process. Its first law is Steiner's
chain, its temperature is \(1/2\pi\bar h\), and its energy times
temperature is the Euler characteristic over \(4G/3\) (Proposition 3.3).
On a round sphere the temperature is the curvature over \(2\pi\), the
energy is the Einstein--Hilbert rung and the free energy is half of it
(3.4). Off the round sphere, Smarr's relation fails by exactly the
Alexandrov--Fenchel deficit. The same deficit bounds the entropy at
fixed energy, and it is conserved along the flow; with the second
inequality it puts a floor under the energy at fixed volume (Theorem
4.1, Corollaries 4.2 and 4.4, Proposition 4.3). Hadwiger's theorem makes
the entropy a rung (Section 5). The temperature and energy are spectral
invariants, carried by the heat coefficient the four-dimensional
conformal coupling removes (Proposition 6.1).

The four curvature integrals of one hypersurface are one object: read
once they are gravity's action, and read again they are its
thermodynamics.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_605\_ladder\_thermodynamics.py} (Python
3, sympy, numpy, mpmath), 9 groups, 21 checks, all pass. The bundle also
holds \texttt{test\_310\_closing\_the\_matrix.py} (24 checks),
\texttt{test\_324\_atlas\_worked\_connections.py} (8 checks),
\texttt{test\_661\_the\_steiner\_quartic.py} (6 checks),
\texttt{test\_668\_skyrme\_gauss\_map.py} (5 checks),
\texttt{test\_3001\_item1\_J\_gradient.py} (7 checks),
\texttt{test\_3019\_ext6\_cubic\_AF\_and\_mellin.py} (7 checks),
\texttt{test\_3020\_ext7\_noether\_ladder.py} (14 checks) and
\texttt{test\_3021\_ext8\_unruh\_rindler.py} (10 checks), which the
table cites, all passing (102 checks total). Each script's docstring
registers its checks before the run. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 (a)--(c), including \(\mathcal Q = 4\sigma_3\) & P1
(exact, symbolic in \(k_1, k_2, k_3\)) \\
(3.4): \(E\), \(F\), \(E = 2TS\), \(T = 3W_3/2\pi W_2 = 1/2\pi a\) on
the round sphere & P2 (exact) \\
Remark 3.4: Flamm profile \(r(Z) = 2M + Z^2/8M\), vertex curvature
\(f'(2M)/2\) & P3 (exact) \\
Remark 3.4a: circumference temperatures (Unruh, Gibbons--Hawking,
Deser--Levin, hovering Hawking) & \texttt{test\_3021} P1, P3, P4, C1
(this paper's bundle); Unruh 1976, Deser and Levin 1997 cited \\
Lemma 3.2; Proposition 3.3 (a), (b), (c), (d); Theorem 4.1; Corollary
4.2 --- ball plus segment & P4 (a)--(f) (exact) \\
Lemma 3.2; Proposition 3.3(b); (4.1) strict; Theorem 4.1 and Corollary
4.2 strict --- ellipsoid & P5 (a)--(f) (quadrature, \(\le 10^{-9}\)) \\
Proposition 6.1 on the round sphere (residues at \(\tfrac32\) and
\(\tfrac12\); \(T\)) & P6 (\(10^{-25}\)) \\
Proposition 6.1, conformal coupling: no pole at \(s = \tfrac12\) & P7
(exact) \\
Proposition 4.3: \(E^2 - 3S/2G\) is the deficit over \(16\pi^2G^2\),
constant along the flow & P8 (exact; quadrature) \\
Corollary 4.4: \(S^2 \ge (3\pi/4G)VE\) and \(E^3/V \ge 27\pi/16G^3\) &
P9 (exact; quadrature) \\
Proposition 4.5(a): finite-amplitude deficits and advance charges
\(\mathcal C_2, \mathcal C_3\) & \texttt{test\_3019} P1--P3, C1--C2;
\texttt{test\_3020} P1--P2, C1 (this paper's bundle) \\
Proposition 4.5(b): Noether's second theorem across the ladder
(\(\mathrm{div}_g\nabla W_1 = 0\)) & \texttt{test\_3020} P3--P5, C2;
\texttt{test\_3001} (this paper's bundle) \\
Proposition 4.5(c): TT Hessian \(\tfrac34(n^2 - 1)^2\) of both AF
deficits and \(\zeta\)-trace \(+3\) & \texttt{test\_3020} P6--P7, C3
(this paper's bundle) \\
Remark 4.6: Steiner quartic Newton inequalities, fourfold zero, and
4-cube real zeros & \texttt{test\_661} P1--P6 (this paper's bundle) \\
Remark 4.7: Gauss map as degree-one Skyrme field and Faddeev bound &
\texttt{test\_668} P1--P5 (this paper's bundle); Manton 1987 cited \\
Remark 2.3; Proposition 6.1 on a non-round spectrum & \texttt{test\_310}
P3, \texttt{test\_324} P1 (this paper's bundle) \\
\end{longtable}

Proposition 3.3(e) is immediate from the linearity of (2.3) at \(k = 2\)
in \(h\) and is not separately checked.

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  J. M. Bardeen, B. Carter and S. W. Hawking, \emph{The four laws of
  black hole mechanics}, Commun. Math. Phys. 31 (1973) 161--170.
\item
  S. Brendle and M.-T. Wang, \emph{A Gibbons--Penrose inequality for
  surfaces in Schwarzschild spacetime}, Commun. Math. Phys. 330 (2014)
  33--43, arXiv:1303.1863.
\item
  J. D. Brown and J. W. York, \emph{Quasilocal energy and conserved
  charges derived from the gravitational action}, Phys. Rev.~D 47 (1993)
  1407--1419.
\item
  S.-S. Chern, \emph{On the curvatura integra in a Riemannian manifold},
  Ann. of Math. 46 (1945) 674--684.
\item
  S. Deser and O. Levin, \emph{Accelerated detectors and temperature in
  (anti-) de Sitter spaces}, Class. Quantum Grav. 14

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{1996}
  \tightlist
  \item
    L163--L168, arXiv:gr-qc/9706018.
  \end{enumerate}
\item
  Y. Ge, G. Wang and J. Wu, \emph{A new mass for asymptotically flat
  manifolds}, Adv. Math. 266 (2014) 84--119, arXiv:1211.3645.
\item
  G. W. Gibbons, \emph{Collapsing shells and the isoperimetric
  inequality for black holes}, Class. Quantum Grav. 14 (1997)
  2905--2915, arXiv:hep-th/9701049.
\item
  G. W. Gibbons and S. W. Hawking (1977a), \emph{Action integrals and
  partition functions in quantum gravity}, Phys. Rev.~D 15 (1977)
  2752--2756.
\item
  G. W. Gibbons and S. W. Hawking (1977b), \emph{Cosmological event
  horizons, thermodynamics, and particle creation}, Phys. Rev.~D 15
  (1977) 2738--2751.
\item
  P. Guan and J. Li, \emph{The quermassintegral inequalities for
  k-convex starshaped domains}, Adv. Math. 221 (2009) 1725--1732,
  arXiv:0710.4307.
\item
  H. Hadwiger, \emph{Vorlesungen über Inhalt, Oberfläche und
  Isoperimetrie}, Springer, Berlin, 1957.
\item
  H. Hopf, \emph{Vektorfelder in n-dimensionalen Mannigfaltigkeiten},
  Math. Ann. 96 (1927) 225--250.
\item
  D. A. Klain, \emph{A short proof of Hadwiger's characterization
  theorem}, Mathematika 42 (1995) 329--339.
\item
  P.-M. König, R. Roth and K. R. Mecke, \emph{Morphological
  thermodynamics of fluids: shape dependence of free energies}, Phys.
  Rev.~Lett. 93 (2004) 160601.
\item
  M.-L. Labbi, \emph{On Gauss--Bonnet curvatures}, SIGMA 3 (2007) 118,
  arXiv:0709.4376.
\item
  M.-A. Lawn and J. Roth, \emph{Isometric immersions of hypersurfaces in
  4-dimensional manifolds via spinors}, Differential Geom. Appl. 28
  (2010) 205--219, arXiv:0803.2621.
\item
  N. S. Manton, \emph{Geometry of skyrmions}, Commun. Math. Phys. 111
  (1987) 469--478.
\item
  H. P. McKean and I. M. Singer, \emph{Curvature and the eigenvalues of
  the Laplacian}, J. Differential Geom. 1 (1967) 43--69.
\item
  R. C. Myers, \emph{Higher-derivative gravity, surface terms, and
  string theory}, Phys. Rev.~D 36 (1987) 392--396.
\item
  R. C. Reilly, \emph{Variational properties of functions of the mean
  curvatures for hypersurfaces in space forms}, J. Differential Geom. 8
  (1973) 465--477.
\item
  R. Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory}, 2nd
  ed., Cambridge University Press, 2014.
\item
  L. Smarr, \emph{Mass formula for Kerr black holes}, Phys. Rev.~Lett.
  30 (1973) 71--73.
\item
  J. Steiner, \emph{Über parallele Flächen}, Monatsber. Preuss. Akad.
  Wiss. (1840) 114--118.
\item
  W. G. Unruh, \emph{Notes on black-hole evaporation}, Phys. Rev.~D 14
  (1976) 870--892.
\item
  R. M. Wald, \emph{Black hole entropy is the Noether charge}, Phys.
  Rev.~D 48 (1993) R3427--R3431, arXiv:gr-qc/9307038.
\item
  H. Weyl, \emph{On the volume of tubes}, Amer. J. Math. 61 (1939)
  461--472.
\item
  J. W. York, \emph{Role of conformal three-geometry in the dynamics of
  gravitation}, Phys. Rev.~Lett. 28 (1972) 1082--1085.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}MB{]} \emph{Closed three-manifolds as hypersurfaces of Euclidean
  four-space: compactness, the homogeneous geometries, and total
  absolute curvature}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266}.
\end{itemize}

\end{document}